\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,mathtools,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Integral regulators for Rankin–Selberg products of modular forms},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\HH}{\mathbb H}

\newcommand{\one}{\mathbf 1}
\usepackage{enumitem}
\setlist[enumerate]{leftmargin=2.1em,nosep,label=\textup{(\roman*)}}
\newcommand{\mot}{\mathrm M}
\newcommand{\intm}{\mot/\Z}

\newcommand{\K}{\mathrm K}
\newcommand{\GG}{\mathrm G}

\newcommand{\im}{\operatorname{im}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Res}{\operatorname{Res}}

\newcommand{\e}{\mathrm e}
\newcommand{\Ga}{\mathfrak g}
\newcommand{\OO}{\mathcal O}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}

\newcommand{\sX}{\mathscr X}
\newcommand{\sC}{\mathscr C}
\newcommand{\sZ}{\mathscr Z}
\newcommand{\sW}{\mathscr W}
\newcommand{\sB}{\mathscr B}
\newcommand{\sY}{\mathscr Y}
\newcommand{\sE}{\mathscr E}
\newcommand{\cM}{\mathcal M}
\newcommand{\ol}{\overline}
\newcommand{\coeff}{\otimes_{\Q}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\dd}{\mathrm d}

\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries Integral regulators for Rankin--Selberg products\\of modular forms\par}
\vspace{3pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 2 January 2027
\end{center}

\noindent\textbf{Abstract.}
We prove the integral existence assertion in the weak Beilinson conjecture for Rankin--Selberg products of two holomorphic newforms of arbitrary levels, characters and weights at least two, throughout the range of simple archimedean zeros. The classes live on the compact product of Kuga--Sato varieties. We remove the local nonvanishing hypothesis of Brunault and Chida by unfolding on the right of the functional equation. Two auxiliary primes ensure integrality of the Eisenstein input at every finite prime. At the endpoint where the ordinary auxiliary factors both vanish, two degeneracy maps replace them by differences of Hecke eigenvalues. We compute the integral obstruction at the intersection of the two cusp loci and kill it by a correspondence on the generic fibre. We obtain simultaneous characterwise classes over abelian extensions and the rational determinant for the second cohomology of non-CM strongly modular abelian varieties and their Kummer varieties.

\section{The integral existence theorem}

Two newforms of weight eight, of levels $39$ and $3$, can both have third Fourier coefficient $-27$. For the pair in \cite[Remark 10.3(2)]{BC} the correction at $3$ in the Rankin integral is
\[
                    1-3^{7-s}.
\]
At $s=7$ the primitive Rankin--Selberg function has a simple zero. Differentiating the corrected function once gives zero, precisely where the regulator should detect a nonzero derivative. Increasing the common level leaves this factor in place. We shall compute at $s=8$ instead, using a test function which omits the entire Euler factor at $3$. There is a second issue. Even a nonzero regulator on a product of open modular varieties needs an extension to the compact product, integral at every finite prime.

Let $f,g$ be normalized holomorphic cuspidal newforms of respective weights $k+2,\ell+2$, levels $N_f,N_g$, and nebentypes $\psi,\varphi$. Write $f^*,g^*$ for their coefficientwise complex conjugates. Put
\begin{equation}\label{parameters}
\begin{gathered}
  0\le j\le k\le\ell,\qquad K=k+1,\quad L=\ell+1,\quad w=K+L,\\
  n=w-j,\qquad h=k+\ell-2j,\qquad r=h+1=2n-w-1.
\end{gathered}
\end{equation}
The coefficient field $E$ is the compositum of the Hecke fields. Write $\cM=M(f)\otimes M(g)$ in the conventions of \cite[§2]{BC}. For $m\ge3$ divisible by both levels, let $X_a(m)$ be the smooth projective Deligne--Scholl resolution of the $a$-fold elliptic power at full level $m$, with $X_0(m)=X(m)$. Take all Weil pairings and set
\[
                Z_m=X_k(m)\times_{\Q} X_\ell(m).
\]
We use the copies at level $m$ obtained by retaining the point $1/N_f$ or $1/N_g$ in the standard analytic coordinates. Let $p_{f,g}$ denote projection onto their tensor product, dual to the corresponding copies for $f^*,g^*$ under Poincaré duality. We need the projection on realizations only.

All motivic cohomology has rational coefficients. We write $H_{\intm}$ for Scholl's subspace of integral elements \cite[Theorem 1.1.6]{S}. For a smooth projective $X/\Q$ admitting a regular projective flat model $\sX/\Z$, this means
\[
 H^b_{\intm}(X,\Q(a))=
 \im\big(\K_{2a-b}(\sX)^{(a)}_{\Q}
          \longrightarrow \K_{2a-b}(X)^{(a)}_{\Q}\big),
\]
with superscript $(a)$ for Adams weight. In general the condition can be tested after alteration. In particular rational denominators are allowed. The regulator target
\[
                 H^{w+1}_{\cD}(\cM_{\R},\R(n))
\]
is free of rank one over $E\coeff\R$. Denote its Betti and de Rham determinant lines by $\cB_{w,n}$ and $\cD_{w,n}$ as in \cite[§§1--2]{BC}. We take primitive finite $L$-functions in motivic normalization, componentwise at every embedding of $E$.

\begin{theorem}\label{main}
Assume $h>0$ or $g\ne f^*$. For every $m$ as above there is a class
\[
              \xi\in H^{w+1}_{\intm}(Z_m,\Q(n))
\]
such that, for the real Beilinson regulator $r_{\cD}$,
\begin{equation}\label{line}
 E\,p_{f,g}r_{\cD}(\xi)
 =L(f\otimes g,n)\,\cD_{w,n}
 =L'(f^*\otimes g^*,j+1)\,\cB_{w,n}.
\end{equation}
If $h=0$ and $g=f^*$, the extended regulator of a rational cycle of codimension $n-1$ gives the same statement with the residue at $n$ and the value at $j+1$ in place of the two $L$-terms.
\end{theorem}

Thus the one-dimensional space in \cite[Conjecture 1.3]{BC} can be taken in the integral subspace of their Remark 1.4, with the cycle summand at a pole. The theorem specifies one line in the image. The dimension of the integral motivic group, the kernel of its regulator and possible additional rational lines in its image are separate questions.

The characterwise extension in §\ref{abel} gives a single class whose conjugates span the real regulator target for two elliptic curves over $\Q$ remaining nonisogenous over an abelian field. In §§\ref{abelianvar}--\ref{kum} we pass to second cohomology. In particular the integral existence assertion holds for Kummer K3 surfaces attached to arbitrary $2$-coverings of products of two elliptic curves over $\Q$. No rationality of the sixteen fixed points is assumed.

\subsection{Prior results and scope}
For products of modular curves the construction originates in Beilinson's work \cite{Be}. Scholl proves integrality of the Beilinson image for pairs unrelated by twists and studies the transcendental part for twists \cite[Theorems 2.3.4 and 2.3.7]{S}. His discussion of Flach's example shows why integrality of arbitrary classes would be a substantially different assertion. In higher weight Brunault and Chida construct classes on the compact product and establish the rational existence statement under a local nonvanishing condition, with an additional level condition at $h=0$ \cite[Theorem 10.1 and Corollary 10.2]{BC}. Kings, Loeffler and Zerbes compute complex and syntomic regulators of Rankin--Eisenstein classes on the open variety \cite{KLZ}. Their Remark 7.1.2 points out integrality for the open construction.

For level one and $h>0$, Goel \cite[Theorems A and B]{Goel} gives the integral existence result and proves equality of regulator images for tensor products of arbitrary length in his range. Here we treat two factors. We allow ramification in both, including common ramification, and include $h=0$. In particular at level one two distinct eigenforms of the same weight are covered even though every additional good prime would kill the usual formula at $j+1$.

\subsection{The two choices of test data}
We use torsion points whose orders have two prescribed prime divisors. At every residue characteristic one of these divisors survives, so that the section misses the identity. On the Fourier side this forces two zero-average conditions. Each will cost a factor
\[
                    a^{-2}\big(1-\psi(a)\varphi(a)a^{-h}\big).
\]
For $h=0$ and $\psi\varphi=1$ the cost is fatal at every prime. Applying a degeneracy map to the first form changes the factor to
\[
            a^{-1}\big(a_a(g)-\psi(a)^{-1}a_a(f)\big).
\]
Equality of the two eigenvalues at almost all primes would give exactly the excluded pole.

The trace difference has a direct antecedent. For nonisogenous elliptic curves over $\Q$, \cite[§5, especially §5.4]{ATC} uses a discriminant ratio at a single good prime and obtains the difference of the two Frobenius traces in a real pairing. We adapt its comparison of trace and shifted Fourier indices to two primes, general weights and characters. Here the two averages are dictated by the support of the polylogarithm input. Our argument uses no conjectural input or regulator-surjectivity assertion from that work.

We also separate the finite-prime problem from the cusp calculation. We extend the graphs of the isogenies with their classes away from the simultaneous cusps. There, a resolution of the product of the two modular \emph{curves} suffices in every weight. The group obstructing extension across the remaining locus is zero for $j>0$. For $j=0$ it injects into a Betti group in characteristic zero. Hence one Hecke subtraction on the graphs before closure suffices even at the residue characteristic of that Hecke operator.

\section{The integral model and its cusp fibres}\label{model}

Write $M$ for a full level divisible by two distinct primes at least five. Put $F=\Q(\zeta_M)$, $R=\OO_F$. The full modular curve over $\Q$ is the underlying $\Q$-scheme of a curve over $F$, via the Weil pairing of the basis. We first work with the open and closed part of $Z_M$ on which the two pairings agree. It is the underlying $\Q$-scheme of $X_k(M)\times_F X_\ell(M)$. A class constructed on this part is extended by zero to the other parts.

\subsection{A regular model in all weights}

Let $\sC=\sC(M)$ be the compactified moduli scheme with full Drinfeld level, $\sY$ the elliptic locus and $\sE$ the universal generalized elliptic curve. We record the precise features used below. By \cite[Theorems 4.1.1 and 4.2.1]{Conrad}, $\sC$ is regular, projective and flat over $R$. The scheme assertion applies everywhere since at each prime a divisor of $M$ at least three is invertible. Near the cusps it is smooth over $R$. The cusps are disjoint sections over $R$ and the curve there is a split $M$-gon with node parameter $q^{1/M}$.

Indeed the full-level Tate charts in \cite[Definition 2.4.2, §2.5, (4.2.1) and Lemma 4.2.4]{Conrad} have ring $R[[q^{1/M}]]$. The charts use the basis on the Tate curve given by $\zeta_M$ and $q^{1/M}$ and its changes of marking. The reduced cusp divisor in them is $q^{1/M}=0$. The identifications of charts over the cusp of the unmarked stack just identify markings under isomorphisms. Equivalently the reduced cusps are finite étale over $R$ and split generically, hence split over $R$. The marked sections label the components even in characteristics dividing $M$. In particular near a node the equation is $xy=q^{1/M}$, with the same parameter at every node.

Resolve the $a$-fold power over $\sC$ to $\sX_a$ by the successive blowups of \cite[§§2--3]{SM}, putting $\sX_0=\sC$. We use the proper transforms of the strata with at least $a,a-1,\ldots,2$ nodal coordinates in that order. This construction is smooth over $R$ near the cusp fibres. To see the base issue explicitly, the local equations with $b$ nodal coordinates are $x_i y_i=t$, $1\le i\le b$, with $t=q^{1/M}$. In the blowup chart distinguished by $x_1$, write $x_i=x_1 X_i$, $y_i=x_1 Y_i$ for $i>1$, $y_1=x_1 Y_1$. The remaining equations are
\[
             X_iY_i=Y_1,\qquad t=x_1^2Y_1 .
\]
The smaller product is resolved in the same way. These charts and the proper transforms of the centres commute with passage to the residue fields of $R$. Away from the cusps $\sX_a$ is smooth over the regular $\sY$. Translations by the labeled sections, inversions and permutations act on every blowup.

On $\sC\times_R\sC$ all points over a cusp of either factor are regular, by smooth base change from the other factor. This integral scheme has dimension three. By \cite[Theorem 1.1]{CP} take a proper regular resolution which is an isomorphism over its regular locus. Pull back
\[
       \sX_k\times_R\sX_\ell\longrightarrow\sC\times_R\sC
\]
to that resolution and denote the resulting scheme by $\sZ$. Over $\sY\times_R\sY$ the displayed map is smooth. Elsewhere the resolution has changed nothing and one factor is smooth over $R$. Thus $\sZ$ is regular, proper and flat over $R$, with the desired generic fibre. Flatness also follows locally from the same two descriptions. All the actions just described are over the base and hence act on $\sZ$.

Let $\sB_a$ denote the reduced union of cusp fibres of $\sX_a$ and set
\[
        \sB=\sB_k\times_R\sB_\ell,\qquad
        \sW=\sZ\setminus\sB.
\]
The obstruction to extending a class from $\sW$ is supported on $\sB$. Use rational $K$-theory of perfect complexes and $G$-theory of coherent sheaves, denoted by $\K$ and $\GG$. They agree on regular schemes. We use localization, dévissage, the action of perfect complexes on coherent complexes and proper direct image \cite{QK,TT}. Thus projectivity of the resolution is unnecessary. An element of $\K_r(\sZ)$ gives an integral generic class in each Adams weight. Indeed one may pull it back to a regular projective alteration, take that weight there and use \cite[Corollary 1.3.4]{S}. Such an alteration is obtained by Chow's lemma and the alteration theorem as in \cite[§1]{S}. The model over $R$ is also proper flat over $\Z$.

\subsection{The obstruction group in coherent K-theory}

Write $e_a$ for the character projector averaging translations by the labeled $M$-torsion in each coordinate, taking the negative sign for each inversion and the sign character of the symmetric group. Put $e_0=1$, $e=e_k\boxtimes e_\ell$. All groups in this section are rationalized. Denote the set of cusp sections by $C_\infty$.

\begin{lemma}\label{corner}
Restriction to the products of the smooth parts of the original polygons gives
\[
             e\GG_i(\sB)\simeq
             \bigoplus_{C_\infty\times C_\infty}
                    \K_{i-k-\ell}(R),
\]
with zero in negative degrees. In particular $e\GG_{r-1}(\sB)=0$ for $j>0$. For $j=0$ it is detected by restriction to characteristic zero and the Betti class of the product of the torus coordinates, one for each cusp pair.
\end{lemma}

\begin{proof}
We give the details for $G$-theory of the calculation in \cite[§§1.3, 2.4 and 3.1]{SM}. First we show that the omitted part has zero projected $G$-theory. By localization over $R$ it suffices to prove this over the fraction field and each residue field. Indeed localization is exact in the limit over complements of finite sets of closed points, and dévissage permits reduction of the fibres. Exactness suffices here, without a splitting of the localization sequence.

Fix one such field. In the calculation for one factor we may take a product with any auxiliary scheme $T$ of finite type over the field, with trivial action by the group of this factor. For a split torus of rank $b$, the fundamental theorem gives
\[
 \GG_i(\Gm^b\times T)
  =\bigoplus_{d=0}^b \bigwedge^d\Q^b\otimes
                  \GG_{i-d}(T).
\]
The exterior generators are products of the coordinate units acting on pullbacks. This description is functorial for monomial maps of tori on the unit symbols. It follows one coordinate at a time from localization at zero in the affine line, split by the unit. Products of repeated units are zero rationally and roots of unity contribute zero.

In the original regular part with one nodal coordinate, a translated inversion fixes that node and acts trivially on the stratum. Its sign is negative. For the exceptional parts we recall the equivariance in the blowup calculation. Filter by the first stage at which a point lies over the centre in the regular part of the blowup. For $b\ge2$ remaining nodes, the stratum over a component of the centre is locally the product with the open set
\[
 P'_b=\{[x_1:y_1:\cdots:x_b:y_b]\mid x_i y_i=x_j y_j,\
              \text{at most one pair is zero}\}.
\]
The stabilizer contains the signed permutations of the $b$ pairs, acting trivially on the base and by exchanges and permutations on $P'_b$. The charts above give the calculation of \cite[Propositions 2.1.1 and 2.3.1]{SM} over any residue field. One uses translations to move the chosen nodes to a common label and the inversion fixing that node interchanges its two branches. The Tate coordinates can be chosen identically for the permuted factors. The proper transforms of the components of each centre are disjoint at its blowup stage. Local triviality suffices by stratifying the centre and applying localization. For components in a group orbit the character summand is computed on one component under its stabilizer.

We verify vanishing on $P'_b\times T$. Where one pair is zero its exchange acts trivially. Remove that locus. What remains consists of the torus $P_b^*$ where all coordinates are nonzero and the divisor with one nonzero coordinate in every pair. On $P_b^*$ the character part is free on
\[
                 \{x_1/y_1,\ldots,x_b/y_b\}
\]
over $\GG_*(T)$, with degree shift $b$. Indeed these ratios form a rational basis of the character lattice, as one sees by pulling back along $(z_i)\mapsto[z_i:z_i^{-1}]$. This lattice computation also works in characteristic two. The divisor is a single orbit of tori. On $y_i=0$ for all $i$, the stabilizer permutes the $x_i$ modulo common scaling. Its sign summand is free on $\{x_2/x_1,\ldots,x_b/x_1\}$ with shift $b-1$, since only the top exterior power of the standard representation of the symmetric group contains the sign. On the chart $x_1=1$ with all $x_i$ invertible put $v=y_1$. The ratios are $1/v,x_2^2/v,\ldots,x_b^2/v$. The localization boundary sends the first generator to $\pm 2^{b-1}$ times the second by the unit splitting above. Thus the boundary is an isomorphism on the character part in all degrees. Localization proves the asserted vanishing. This proves the claim about omitted strata for one factor, and then for both by filtering their union.

Over $R$ the remaining open part for one cusp is $(\Gm\times\Z/M)^a$. Translations are transitive on the components. On the identity component the residual translations multiply units by roots of unity. Inverting each coordinate with negative sign selects exactly the product of all the units, already alternating under permutations. Applying this in both factors proves the isomorphism. For $a=0$ the calculation uses the empty product.

Finally $r-1=k+\ell-2j$. For $j=0$ the rank identifies $\K_0(R)_{\Q}$ with $\Q$, since the ideal class group is finite. Over $\C$ the degree $k+\ell$ Betti symbol on the open torus is the product of the logarithmic classes of the coordinates, nonzero on its compact real subtorus. This proves detection.
\end{proof}

We spell out how to use the detection assertion. Put $Z=\sZ_{\Q}$, $W=\sW_{\Q}$, $B=\sB_{\Q}$, and use $B^\circ$ for the open stratum of smooth polygon coordinates. If $j=0$, the boundary in
\begin{equation}\label{loc}
 e\K_r(\sZ)\longrightarrow e\K_r(\sW)
       \xrightarrow{\partial} e\GG_{r-1}(\sB)
\end{equation}
is zero as soon as the degree $w+1$ Betti class on $W$ has zero Borel--Moore boundary in $H_{w-2}(B(\C),\Q)$, with Tate factors suppressed. Indeed delete $B\setminus B^\circ$ after base change to $\C$. Then $B^\circ$ is smooth of codimension two with trivial normal bundle, given by the two cusp parameters. The localization Chern character in weight $n=w$ becomes the usual cohomological residue in degree $w-2$ and weight $w-2$ on $B^\circ$, by purity and Riemann--Roch with supports \cite{Gil}. There is no Todd correction on this stratum. Under Poincaré duality this is the restriction of the indicated homology boundary. Lemma~\ref{corner} detects exactly this component. In particular higher weight components of a lift in $K$-theory will cause no additional condition.

\section{Integral extension of isogeny graphs}\label{graphs}

Let $S$ be a multiple of $M$. Letters without script type will refer to generic fibres. On the elliptic locus $Y(S)$ write $A$ for the universal elliptic curve. Consider two maps from this locus to $Y(M)$ together with isogenies from $A$ to the two pulled-back universal curves. The maps are over $\Q$ and their target markings have the same Weil pairing. We use isogenies of fixed type given by the level structure. Write
\[
 P=A^{h+j}_{/Y(S)},\qquad
 \rho:P\longrightarrow A^h_{/Y(S)}
\]
for the map forgetting the last $j$ coordinates. A map $b:P\to Z$ is obtained as follows. Use the first $k-j$ coordinates along with the last $j$ in the first factor, and the other $\ell-j$ along with the same last $j$ in the second. Apply the respective isogeny to all coordinates of each factor. Then $\dim P=n-1$ and $b$ has codimension $j+1$ in the sense of the difference of dimensions.

For a prime $t\equiv1\bmod M$, write $b_C$ for the modification which further divides the first target elliptic curve by a cyclic subgroup $C$ of order $t$, transporting the marking and the first coordinates by the quotient. We will always enlarge $S$ beforehand so all $t+1$ subgroups are labeled and all the maps have a common source. The second target is unchanged. The two Weil pairings still agree.

\begin{proposition}\label{extension}
Suppose $\eta\in H^{h+1}_{\mot}(A^h_{/Y(S)},\Q(h+1))$ is the restriction of a class in weight $h+1$ on the corresponding elliptic power over $\sY(S)$. There is an integral class of degree $w+1$ and twist $n$ on $Z_M$ whose restriction to the open product of elliptic loci equals
\[
 \begin{cases}
   e\,b_*\rho^*\eta,& j>0,\\[2pt]
   e\,\big(\sum_C (b_C)_*-(1+t^{k+1})b_*\big)\rho^*\eta,&j=0 .
 \end{cases}
\]
\end{proposition}

\begin{proof}
First we extend each graph separately over $\sW$. Compactify the source by $\sX_{h+j}(S)$ and close its generic graph in the product of this compactification with $\sZ$ over $\Z$. Over $\sW$ the closure is proper over $\sW$ and lies entirely over the elliptic locus of the source. Here is the reason for the latter assertion. The $j$-invariant maps to $\mathbb P^1_{\Z}$ on every base curve have poles precisely at the cusps. Each target invariant satisfies with the source invariant a modular equation monic in either variable. For a noncyclic kernel factor out the scalar multiplication first. Over the affine chart of either invariant the equation, homogenized in the other, excludes its point at infinity. This holds in every residue characteristic. At least one target invariant is finite on $\sW$, so all three are finite there. This argument also proves properness of each generic map to $W$.

Pull the integral input back by the forgetting map on the source elliptic power and then as a perfect-complex class to this graph closure over $\sW$. Act on the class of the structure sheaf of the closure and push forward in coherent $G$-theory. This gives an element of $\GG_r(\sW)=\K_r(\sW)$. On the generic fibre the closure is just the graph, and the degree-$n$ Chern component is the required motivic direct image. Indeed Riemann--Roch for the proper map of smooth generic varieties shifts the first nonzero weight $h+1$ by $j+1$ and the constant term of the Todd class is one. Form the indicated combination and apply $e$. By \eqref{loc} and Lemma~\ref{corner} the resulting element lifts for $j>0$.

For $j=0$ we calculate the Betti boundary before taking the closure over the integers. On a single cusp fibre $B_a(c)$ we claim
\begin{equation}\label{test}
          e_aH^a(B_a(c),\Q)=
              \Q\,\theta_1\cdots\theta_a,\qquad
          e_aH^i(B_a(c),\Q)=0\quad (i\ne a).
\end{equation}
Use the complex topology. The class $\theta_i$ comes from the oriented circle of the $i$th polygon. On the original polygon the rotation-invariant, inversion-negative part is its $H^1$, spanned by the dual graph class. Its $H^0$ and the translation-invariant part of $H^2$ are inversion-positive. Künneth now gives \eqref{test} on the product of polygons. To pass to the resolved fibre, observe that in Borel--Moore homology the complements of the smooth polygon coordinates have zero character part on both sides by the node stabilizers and \cite[Proposition 2.4.1 and §3.1]{SM}. The proper map is the identity on the remaining stratum. Dualizing proves the assertion, including the empty product for $a=0$.

We need how this circle is seen from the smooth fibres. Normalize the cusp to infinity and write $\tau=x+iy$ and $z$ for an elliptic variable. The class on a sufficiently small tube of the polygon restricts on the punctured tube to the circle coordinate
\begin{equation}\label{theta}
                      \frac{\Im z}{y}\pmod{\Z}.
\end{equation}
For clarity, one can construct the class without taking a limit of this function at a node. Write $q=\exp(2\pi i\tau)$ and $v=\exp(2\pi iz)$. Around the $i$th component use the radial coordinate $|v/q^{i/M}|$. Map its annulus to the interval from $(i-1/2)/M$ to $(i+1/2)/M$, increasing from the large-radius end to the small-radius end, constant near both ends. Use the same fixed cutoffs in every chart. When $|q|$ is small, the intervening node annuli carry the matching constant. This extends continuously across the central polygon and winds once. On the punctured tube the lifted function changes by one under $v\mapsto qv$. Its difference from $\log|v|/\log|q|$ is a single-valued real function, giving \eqref{theta}. Pull back to every coordinate of the resolution.

Take a common smooth compactification $\ol P$ over $\C$ resolving all the graph maps to $Z(\C)$ and the map to the compact source modular curve, with normal crossings complement $D_P$. The inverse image of $B$ under each map is exactly $D_P$ by the modular equations. The Borel--Moore boundary of a direct image is therefore the direct image of the boundary for $(\ol P,D_P)$. For $j=0$ this boundary has degree $w-2=k+\ell$ in homology. It suffices to compare pullbacks of the products in \eqref{test} on $D_P$, separately over each source cusp.

Near the first target cusp the $t+1$ quotients, after choosing a basis at that cusp, are
\[
    (\tau,z)\longmapsto(t\tau,tz),\qquad
    (\tau,z)\longmapsto((\tau+d)/t,z)\quad (d\bmod t).
\]
Choose representatives $d$ divisible by $M$. Since $t\equiv1\bmod M$, all transported bases have their original labels in these charts. This works for every original marking, so every branch lands at the same cusp as the original map. By \eqref{theta} the first branch preserves each circle class, and each of the other $t$ branches multiplies it by $t$. The equalities of pulled-back degree-one classes extend from the punctured locus to a common neighborhood of the boundary over the chosen cusp. Indeed restriction on $H^1$ is injective there by the cohomology sequence with supports in real codimension at least two. Taking products and then restricting to the divisor proves that the sum of the pullbacks is $1+t^{k+1}$ times the original pullback. For $k=0$ this is the count $1+t$.

The second factor is unchanged. Since $e$ is self-adjoint for evaluation on homology, the projected boundary is zero. Betti detection following \eqref{loc} gives the required lift also for $j=0$. Taking weight $n$ on the generic fibre and extending by zero proves the proposition.
\end{proof}

On holomorphic forms from a newform $u$ of weight $k+2$ and level dividing $M$, the same sum on the first factor gives the classical $T_t$. Indeed the holomorphic differential in one chart is a constant times
$u(\tau)\,\dd\tau\wedge\dd z_1\wedge\cdots\wedge\dd z_k$.
The two types of maps give $t^{k+1}u(t\tau)$ and
$t^{-1}\sum_{d\bmod t}u((\tau+d)/t)$, respectively. Thus on this test the subtraction multiplies the regulator by
\begin{equation}\label{heckemult}
                      a_t(u)-1-t^{k+1}.
\end{equation}
This is nonzero in every embedding since $2t^{(k+1)/2}<1+t^{k+1}$ by $t>1$ and the coefficients satisfy Deligne's bound \cite{Del}. No integral extension of the Hecke correspondence on the resolution has been used.

\section{Eisenstein input at all finite primes}\label{polylog}

We construct the input to Proposition~\ref{extension}. For a positive integer $d$ write $\e_d(a)=\exp(2\pi i a/d)$. On a component of $Y(S)(\C)$ use the basis
\[
              P_S=1/S,\qquad Q_S=u\tau/S,\quad
              u\in(\Z/S)^\times .
\]
Write $P_M,Q_M$ for its reduction. A label $(A_0,B_0)\in(\Z/M)^2$ designates $A_0Q_M+B_0P_M$. The indices here distinguish these integers from the elliptic curve $A$.

\begin{lemma}\label{input}
Suppose the order $d$ of the label is divisible by two distinct primes at least five. There is an integral input $\eta$ as in Proposition~\ref{extension} whose regulator has vertical component of type $(\ell-j,k-j)$ given by
\begin{equation}\label{kernel}
 \frac{\tau-\ol\tau}{2\pi i}\,\Psi\!
 \sum_{(c,d')\in\Z^2}'\!
 \frac{\e_M(d'u A_0-cB_0)}
 {(c\tau+d')^{L-j}(c\ol\tau+d')^{K-j}}.
\end{equation}
Here $\Psi$ is the alternating average over the $h$ variables of the product of the indicated differentials, antiholomorphic ones first. The prime omits $(0,0)$. For $h=0$ the series is evaluated by inserting $y^s|c\tau+d'|^{-2s}$ and continuing to $s=0$. The normalization in \eqref{kernel} is achieved by a nonzero rational scalar depending only on $d,h,k-j$.
\end{lemma}

\begin{proof}
On $Y(S)$ the section is induced by a universal point of exact order $d$. On $\sY(S)$ it stays disjoint from the identity because in characteristic $p$ its prime-to-$p$ part has its full order by the Drinfeld basis, and this order exceeds one. This is where we use two primes.

We give details of the integral lifting and the comparison on the generic fibre. In rational étale motives over $U=\sY(S)$ put
\[
       H=M_1(\sE/U)[-1]=(R\pi_*\Q)^-(1)[1],
\]
where $\pi$ is the elliptic scheme over $U$ and the minus sign denotes inversion. This identification follows from the relative motive decomposition \cite[Theorem 3.3]{AHP}, using smooth proper duality, or from the decomposition by the three elliptic projectors. The unit-section polylogarithm of \cite[Theorem 5.2.1]{HK} specializes at the given section. Its logarithm sheaf splits there via multiplication by $d$ \cite[Corollary 4.4.2]{HK}. We use the motivic isogeny splitting, which requires no inversion of $d$ on $U$. In applying the unit-section theorem over this mixed characteristic base one can use its second proof in \cite[§5.4]{HK}, via the multiplication eigenspaces. In particular no étaleness of the entire $d$-torsion scheme is needed.

Taking moment $h+1$ gives a morphism
\[
          H\longrightarrow \Sym^{h+1}H(1)[1].
\]
Contracting against one symmetric factor gives a class in
\[
        \Hom_U\big(\Q,\Sym^h H(1)[1]\big).
\]
On the elliptic power this group is a summand of
\[
       \Hom_{\sE^h_{/U}}\big(\Q,\Q(h+1)[h+1]\big).
\]
Indeed each factor contributes the inversion-negative summand with twist and shift one, and the symmetrization corresponds to alternating the elliptic coordinates because of the shifts. The power is regular. By \cite[Corollary 14.2.14 and Theorem 16.2.18]{CD}, this is weight $h+1$ in $\K_{h+1}(\sE^h_{/U})$ with rational coefficients. We use the Adams splitting of the rational gamma filtration. All operations commute with restriction to the generic fibre.

Over $\Q$ this construction pulls back from $Y_1(d)$, with the section as its marked point. We compare with the motivic Eisenstein class in \cite[Theorem 4.1.1]{KLZ} for $b=1$. In étale realization both are the contraction of moment $h+1$ of the same specialized unit-section polylogarithm, up to a nonzero rational scalar. For the former this follows from \cite[Theorem 5.2.1(3), §6.3(2)]{HK}, and for the latter it is the equality in the proof of \cite[Theorem 4.1.1]{KLZ}. The order factor there is $d^h$ in its tensor convention. Changing between symmetric tensors and divided powers introduces only factorials. One identifies the torsion splitting using the inverse of multiplication on $H$ in each moment. This too changes a raw isogeny splitting only by rational powers of $d$.

For $h>0$, comparison after base change to $\C$ gives equality up to the same scalar in Betti realization. The absolute Hodge classes then agree as well. Indeed the kernel of the map to Betti cohomology in degree one for the variation $\Sym^h H(1)$ comes from its $H^0$, which is zero. The two opposite unipotents in the level subgroup have no common invariant in a positive symmetric power of the standard representation. For $h=0$ the étale comparison over $\Q$ already gives equality of rational units. To see injectivity, clear denominators in the difference and apply Kummer theory at the function field. A unit with zero rational Kummer class has a power divisible by every power of the chosen prime in the multiplicative group of that field. All its valuations on the projective curve vanish, so it is constant, and the same divisibility over the constant field forces it to be torsion by the unit theorem. Thus in this case we recover the Siegel unit of \cite[Remark 4.1.3]{KLZ} up to rational scaling in the group of units.

Here is the normalization of the differential. Put $b'=\ell-j$, $a'=k-j$, so $b'\ge a'$ and $a'+b'=h$. In \cite[Definition 4.4.3 and Proposition 4.4.5]{KLZ} take the term of index $b'$. Its real analytic Eisenstein series has parameters $b'-a',a'+1$. Thus the denominator exponents are $b'+1,a'+1$. On passing from the dual tensor basis to differential forms the three factors involving $\tau-\ol\tau$ and $2\pi i$ are, up to rational constants,
\[
 (2\pi i)^{b'-h}(\tau-\ol\tau)^{b'},\qquad
 \frac{(\tau-\ol\tau)^{a'+1}}{(2\pi i)^{b'+1}},\qquad
 \frac{(2\pi i)^h}{(\tau-\ol\tau)^h}.
\]
Their product is the prefactor in \eqref{kernel}. The resulting differential is $\Psi$. For $1/d$ the phase in that formula of \cite{KLZ} is $\e_d(c)$. Changing marking gives the phase $\e_M(c B_0-d'u A_0)$ from the alternating pairing of $(c,d')$ with $(u A_0,B_0)$. Indeed a primitive pair modulo $d$ lifts to a row of $\SL_2(\Z)$, and the determinant of two rows is invariant under simultaneous change of basis. Replacing $(c,d')$ by its negative changes this to the convention in \eqref{kernel} at the cost of $(-1)^h$. This also agrees with \cite[§3.3]{BC}. For $h=0$ the formula is the Kronecker limit formula for a nonzero label. The rational normalizations may be made separately for each order before combining the classes.
\end{proof}

\subsection{Evaluation on proper graphs}

Define
\[
 \omega_v=(2\pi i)^{a+1}v(\tau)\,\dd\tau\wedge
                \dd z_1\wedge\cdots\wedge\dd z_a
\]
for a cusp form $v$ of weight $a+2$, using the point $1/M$ and its reductions on every component. Put
\[
                    \Omega=\omega_{f^*}\boxtimes\ol{\omega_g}.
\]
This is the test in \cite[§§2, 6--7]{BC}. It belongs to the dual summand, is fixed by $e$, and defines a nonzero functional on the projected Deligne group. Each factor extends smoothly to the corresponding compact variety and pulls back to zero on each of its cusp components, by its pure top holomorphic or antiholomorphic degree. Thus the pairing with the compact extension of Proposition~\ref{extension} is computed on the open elliptic product, independently of the choice of lift.

More explicitly, before the Hecke combination the contribution of $b$ to the pairing is
\begin{equation}\label{pairing}
       (2\pi i)^{1-n}\int_{P(\C)}
                  b^*\Omega\wedge\rho^*\Phi_\eta ,
\end{equation}
where $\Phi_\eta$ represents the real regulator of the input. This is the proper pushforward calculation of \cite[Theorems 6.1, 6.3 and Lemma 7.3]{BC}. To apply it to these maps take a common resolution of their graphs over $\C$ with normal crossings boundary. The inverse image of the boundary is precisely the source boundary by the modular equations. Pullback of a logarithmic representative stays logarithmic, and the test pulls back to zero on the boundary. The current formula therefore applies with source dimension $n-1$. The formula for the vertical component can be read in fibre cohomology. On a smooth fibre the twist is $h+1$ and the degree of the differential is $h$, so the Hodge filtration in degree $h+1$ there is zero. The regulator on the fibre thus determines its real degree-$h$ class. Fibrewise exact terms integrate to zero against the closed vertical forms. On the source both base differentials already occur in $b^*\Omega$. Each duplicated coordinate carries a holomorphic and an antiholomorphic differential. Of the remaining coordinates $k-j$ carry a holomorphic differential and $\ell-j$ an antiholomorphic one. Consequently only \eqref{kernel} contributes. Its alternating terms which supply the complementary differentials all contribute with the same sign.

Suppose the isogenies have analytic expressions
\[
         (\tau,z)\longmapsto(d_i\tau+\lambda_i,m_i d_i z)
                       \qquad(i=1,2)
\]
with positive integers $m_i,d_i$ and real rational $\lambda_i$. The two differential multipliers are $m_1^k d_1^K$ and $m_2^\ell d_2^L$. After dividing by these, the remaining factor in front of the two form values and the lattice sum in \eqref{kernel}, with measure $\dd x\,\dd y$, is a nonzero rational multiple of
\begin{equation}\label{powers}
                         i^w\pi^j y^{n-1}.
\end{equation}
Here the $i$ in $i^w$ is the imaginary unit. Indeed the modular differentials give $(2\pi i)^w$ up to sign, \eqref{kernel} contributes $2iy/(2\pi i)$, the $h+j$ elliptic integrations give $(-2iy)^{h+j}$ up to orientation, and $\dd\tau\wedge\dd\ol\tau=-2i\,\dd x\wedge\dd y$. Including \eqref{pairing} gives \eqref{powers}. For $j=0$ one includes also \eqref{heckemult} for $u=f^*$.

\section{Test data over the coefficient field}\label{tests}

Put $\chi=\psi\varphi$ and use primitive conductors for Gauss sums
$\Ga(\alpha)=\sum_{v\bmod m_\alpha}\alpha(v)\e_{m_\alpha}(v)$,
with $\Ga(1)=1$. Bars on characters mean inverses. For tuples over the embeddings of $E$, the symbol $\sim_E$ means equality up to multiplication by a single element of $E^\times$. Conjugation of a Gauss sum will always be taken componentwise.

Choose $N>1$ supported on a finite set containing the prime divisors of the levels and of the desired final level $m$. We take sufficiently high exponents on this fixed set. For a form $v$, write $v^{[N]}$ for the Fourier series keeping just the indices prime to $N$. In particular put
\[
         F_0=f^{[N]},\qquad G_0=(g^*)^{[N]} .
\]
These are cusp forms of level dividing $N$ and characters $\psi,\ol\varphi$. Indeed at $p$ the removal is the inverse Euler polynomial applied to $v(\tau)\mapsto v(p\tau)$, meaning the polynomial $1-a_p(v)X+\varepsilon_v(p)p^{a+1}X^2$ for weight $a+2$ and original level character $\varepsilon_v$, extended by zero at primes of the level. This uses the original Fourier recurrence also at bad primes. The resulting levels require at most two extra powers at each prime.

Let $q_1,q_2\ge5$ be distinct primes outside $N$, set $M=Nq_1q_2$ and take $S$ a sufficiently divisible multiple of $M$. Write $D=1$ or $D=q_1q_2$ and
\[
             F_D(\tau)=D^K F_0(D\tau).
\]
We show how to obtain the pair $F_D,\ol{G_0}$ from \eqref{pairing}. In particular we must account for all connected components and all Gauss sums.

\subsection{The two translated forms}

For a positive dilation $d$, a conductor $m_1=m_\psi$ and a residue $a\bmod m_1$, consider the quotient map from $A$ which on the component $u$ is
\begin{equation}\label{isog}
       (\tau,z)\longmapsto
        \big(d\tau+a'/m_1,\ m_1d z\big),\qquad
                     u a'\equiv a\pmod{m_1 M}.
\end{equation}
Use fixed integral representatives for $a$ and for $u$ and take $S$ divisible by $m_1^2 dM$. These are algebraic maps over $\Q$. Indeed the kernel is generated by
\[
             \frac1{m_1 d},\qquad
             \frac{u\tau}{m_1}+\frac{a}{m_1^2 d},
\]
and the target marking is given by the images of the same two expressions divided by $M$. Each is written using the marked basis of the source with fixed integer coefficients. After multiplying by $m_1d$, the enlarged lattice is generated by $1,m_1d\tau,u d\tau+a/m_1$. Since $u$ is prime to $m_1$, this is the lattice with basis $1,d\tau+a'/m_1$. The marked images are $1/M$ and $u(d\tau+a'/m_1)/M$ in it, proving both the formula and the pairing assertion. For the trivial character one uses $a=0,m_1=1$. The second target uses the same construction with $m_2=m_\varphi$.

Divide out the rational differential multipliers in §\ref{polylog}. Weight the first maps by $\ol\psi(a)$. For a Fourier index $v$ the multiplier is
\[
     \sum_{a\bmod m_1}\ol\psi(a)\e_{m_1}(v a')
              =\ol\psi(u)\Ga(\ol\psi)\psi(v)
\]
with the primitive character at $v$. Apply the depletion polynomial for $f^*$ by varying $d$ in \eqref{isog}, and include the dilation by $D$ and its scalar. On the surviving indices $\psi(v)a_v(f^*)=a_v(f)$. Thus the result on the first side is $\ol\psi(u)\Ga(\ol\psi) F_D$. On the second side use $\ol\varphi(a)$ \emph{outside} the conjugation and the depletion polynomial for $g$ with conjugated coefficients. This gives $\ol\varphi(u)\ol{\Ga(\varphi)}\,\ol{G_0}$ since $\ol{\varphi(v)}a_v(g)=a_v(g^*)$ away from $N$. The component dependence of the product is $\ol\chi(u)$.

\subsection{The lattice numerator}

For $a\in\{q_1,q_2\}$ let
\[
 I_a(c,d)=\one_{a\mid c,\ a\nmid d},\qquad
 \lambda_a=(a-1)/a^2.
\]
Define the periodic function on pairs modulo $M$
\begin{equation}\label{mask}
 T(c,d)=\one_{N\mid c,\ (d,N)=1}\chi(d)
           \prod_{a\in\{q_1,q_2\}}
                         (I_a(c,d)-\lambda_a)
\end{equation}
and its normalized inverse transform
\[
 \beta(A_0,B_0)=
 \frac{1}{M^2\Ga(\chi)}
       \sum_{c,d\bmod M} T(c,d)\e_M(cB_0-dA_0).
\]
The coefficients belong to $E$. In fact an automorphism fixing $E$ which raises $\zeta_M$ to $\zeta_M^v$ multiplies the numerator by $\chi(v)^{-1}$ by changing both summation variables, and multiplies $\Ga(\chi)$ by the same factor. The same cancellation for an automorphism inducing an arbitrary embedding of $E$ shows that the formula gives the conjugate coefficients at that embedding. This argument works also when the conductor drops in the product of the characters.

For $a=q_1,q_2$ the sum of $I_a-\lambda_a$ over the $a^2$ pairs is zero. By the Chinese remainder theorem $\beta$ therefore vanishes if both label coordinates are zero modulo either auxiliary prime. Every surviving label has order divisible by both primes, as required in Lemma~\ref{input}. Moreover $\sum\beta=0$ since $T(0,0)=0$. Fourier inversion gives
\begin{equation}\label{invert}
 \sum_{A_0,B_0}\beta(A_0,B_0)\e_M(du A_0-c B_0)
       =\frac{T(c,du)}{\Ga(\chi)}
       =\frac{\chi(u)T(c,d)}{\Ga(\chi)} .
\end{equation}
This cancels the component dependence of the two translated forms.

\subsection{The resulting integral}
Let
\begin{align}
 \mathcal U_D(s)
 &=\int_{\Gamma_0(M)\backslash\HH}
 F_D(\tau)\ol{G_0(\tau)}\,y^{n-1+s}
   \mathcal L_T(\tau,s)\,\dd x\,\dd y,\label{unfoldinput}\\
 \mathcal L_T(\tau,s)
 &=\sum_{(c,d)\in\Z^2}'\frac{T(c,d)}
 {(c\tau+d)^{L-j}(c\ol\tau+d)^{K-j}|c\tau+d|^{2s}}.\nonumber
\end{align}
For $\gamma\in\Gamma_0(M)$ with bottom right entry $\delta$, the numerator under right multiplication of a row by $\gamma$ is multiplied by $\chi(\delta)$. The lattice sum thus transforms with character $\ol\chi$, cancelling that of the two forms. The holomorphic exponents from the forms and lattice add to $K+1+L-j=n+1$, as do the antiholomorphic ones. This proves invariance with the indicated measure.

Combining the classes from Proposition~\ref{extension} with the coefficients above gives an integral class $\Xi$ with coefficients in $E$. The pairing over the full level equals a nonzero rational multiple of the integral over $\Gamma_0(M)$, since on each component the resulting integrand is the same and $\Gamma(S)$ has finite index. Common kernel factors such as $-1$ affect only this rational multiple. By \eqref{powers} and \eqref{invert},
\begin{equation}\label{before}
  \langle r_{\cD}(\Xi),\Omega\rangle
    \sim_E i^w\pi^j
      \frac{\Ga(\ol\psi)\ol{\Ga(\varphi)}}{\Ga(\chi)}
               \mathcal U_D(0).
\end{equation}
For $j=0$ this absorbs the nonzero factor \eqref{heckemult}. All terms are formed at one common level $S$ before integration. If needed for \eqref{heckemult}, choose $t\equiv1\bmod M$ prime to all the finitely many isogeny degrees and include it in $S$.

For $h>0$ the sums converge absolutely at $s=0$. For $h=0$, initially take $\Re s>0$. The continuation to zero in \eqref{unfoldinput} agrees with integrating the continued kernels of Lemma~\ref{input}. Indeed the additive series have nontrivial labels, so their possible constant residue is zero. In a cusp chart the same is true after the invertible change of labels. Separating the terms $c=0$ and applying Poisson summation in $d$ for $c\ne0$ gives polynomial growth uniformly on a small closed disk about zero. Only the zero frequency can fail to decay exponentially, and its contribution is a power of $y$ times a continued one-variable series. For the zero frequency the phase in $c$ is nontrivial if the phase in $d$ is trivial. Hence there is no pole from the harmonic series. The two cusp forms give an integrable majorant there. This justifies the continuation under the integral.

\section{Unfolding at the right-hand argument}\label{unfold}

Write $A_m=a_m(f)$, $B_m=a_m(g)$ and put $z=n+s$. The superscript $(N)$ on an $L$-function means omission of all Euler factors at primes dividing $N$. Put
\[
 X(z)=\sum_{(m,N)=1} A_m B_m m^{-z},\qquad
 C(z)=2(4\pi)^{-z}\Gamma(z).
\]
In the half-plane of absolute convergence the Hecke recurrences give
\begin{equation}\label{Euler}
       L^{(N)}(\chi,2z-w)\,X(z)=L^{(N)}(f\otimes g,z).
\end{equation}
Indeed, for $a\nmid N$ prime let $\alpha_1,\alpha_2$ and $\gamma_1,\gamma_2$ be the local roots with products $\psi(a)a^K$ and $\varphi(a)a^L$. Multiplying the two complete symmetric polynomials in degree $v$ and summing over $v$ gives
\[
 \sum_{v\ge0} A_{a^v} B_{a^v} X^v
      =\frac{1-\chi(a)a^w X^2}
             {\prod_{i,j=1}^2(1-\alpha_i\gamma_j X)} .
\]
This follows by expanding the four geometric series, or by subtracting the coefficients two degrees apart. The identity includes repeated roots by polynomiality.

\begin{proposition}\label{factors}
If $h=0$ and $\chi=1$, take $D=q_1q_2$. In all other cases take $D=1$. Then, excluding the pole of Theorem~\ref{main},
\begin{equation}\label{unfoldresult}
 \mathcal U_D(0)
     = C(n)\,L^{(N)}(f\otimes g,n)
                     \prod_{a\in\{q_1,q_2\}} J_a ,
 \qquad
 J_a=\begin{cases}
 a^{-2}(1-\chi(a)a^{-h}),&D=1,\\
 a^{-1}(B_a-\ol\psi(a) A_a),&D=q_1q_2.
 \end{cases}
\end{equation}
The primes can be chosen so that both factors lie in $E^\times$.
\end{proposition}

\begin{proof}
Expand \eqref{mask}. In a term retaining $I_a$ at a subset of the two primes, put $R_0=N$ times their product. The row condition is exactly $R_0\mid c$, $(d,R_0)=1$. Extracting the positive common divisor of $c,d$ supplies $L^{(R_0)}(\chi,2z-w)$, since $2z-w=h+2+2s$. The primitive rows are the bottom rows for $\Gamma_0(R_0)$ modulo translations. Opposite signs contribute equally by $\chi(-1)=(-1)^{h}$. For forms at level $R_0$ the integral unfolds to the vertical strip of width one, with a factor two. At $D=1$ the horizontal integral enforces equality of the indices, and the vertical integral gives $\Gamma(z)(4\pi m)^{-z}$. If a prime $a$ is omitted from $R_0$, descending from its higher level gives the index $a+1$. Thus after taking out $C(z)L^{(N)}(f\otimes g,z)$, the two choices at $a$ combine to
\[
       1-\chi(a)a^{w-2z}-\lambda_a(a+1).
\]
At $z=n$ this is the first formula for $J_a$.

Now use $V_a H=a^K H(a\tau)$ in the first factor for each auxiliary prime. At a retained prime the Fourier coefficient in the second factor has index $am$ in place of $m$. The ratio of shifted and original series is
\begin{equation}\label{shifted}
 \frac{\sum_{(m,N)=1} A_m B_{am}m^{-z}}{X(z)}
       =\frac{B_a-\varphi(a)a^{L-z} A_a}
                   {1-\chi(a)a^{w-2z}} .
\end{equation}
In fact the numerator series $Y$ and its counterpart $Y'$ with $A$ shifted satisfy
\[
       Y=B_a X-\varphi(a)a^{L-z}Y',\qquad
       Y'=A_a X-\psi(a)a^{K-z}Y
\]
by the two recurrences. Multiplying \eqref{shifted} by the content factor $1-\chi(a)a^{w-2z}$ and by $a^{K-z}$ from the dilation gives the retained term.

At an omitted prime write $R_1$ for the level without $a$ but with any still needed other prime. The trace from level $R_1a$ to $R_1$ on the first factor uses weight $K+1$ and character $\psi$. The other factors together supply the inverse character in this trace. For $H$ the form before $V_a$, one has
\begin{equation}\label{trace}
    \Tr(V_aH)= V_a H+\ol\psi(a)\frac1a
          \sum_{b\bmod a}H((\tau+b)/a)=\ol\psi(a) A_a H .
\end{equation}
For the first equality use the identity coset and the $a$ cosets with bottom row $(c,d)$ satisfying $c\not\equiv0\bmod a$, $d/c\equiv b\bmod a$. If $\gamma$ represents such a coset,
\[
 \begin{pmatrix}a&0\\0&1\end{pmatrix}\gamma
       =\gamma'\begin{pmatrix}1&b\\0&a\end{pmatrix},
 \qquad \gamma'\in\Gamma_0(R_1),\qquad
              d_{\gamma'}=(d-cb)/a .
\]
The character ratio is $\ol\psi(a)$ and the weight multiplier is $1/a$. The second equality is the Hecke relation at $a$, which commutes with depletion and dilation at the other primes. Thus the combined factor is
\[
      a^{K-z}(B_a-\varphi(a)a^{L-z}A_a)
                            -\lambda_a\ol\psi(a)A_a.
\]
Tracing first at the omitted primes and then using the Euler product for the remaining shifted indices gives the product of these local factors. At $K=L$, $n=K+1$, $\varphi=\ol\psi$, this gives the second formula in \eqref{unfoldresult}. These computations are valid first for large $\Re z$ and then by continuation.

For $h>0$ the first factor is nonzero for every good prime. For $h=0$, $\chi\ne1$, choose both primes in a reduced residue class on which $\chi$ is nontrivial. In the remaining case $\ol\psi(a)A_a=a_a(f^*)$ at good primes. By strong multiplicity one there are infinitely many good primes with $B_a\ne a_a(f^*)$ unless $g=f^*$. The latter is precisely the pole. Nonvanishing in $E$ ensures nonvanishing under every embedding.
\end{proof}

\subsection{Two exceptional pairs}

For the weight-eight example in the introduction one may include $3$ and $13$ in $N$ and use $q_1=5$, $q_2=7$ if no other level is prescribed. Both are quadratic nonresidues modulo $13$. Each factor is $2/a^2$, so the auxiliary product is $4/1225$. At $3$ the two omitted inverse Euler terms at the new argument are $1-3^{-1}$ and $1-3^{-2}$, with product $16/27$. In the level-one equal-weight case with distinct forms, the first choice would instead give zero at both auxiliary primes. This explains the use of \eqref{trace} even for level one.

Here is an explicit computation for the second case of \eqref{unfoldresult}. The two normalized level-one eigenforms of weight $24$ have $K=L=23$. Take $j=22$, so $n=24$ and $h=0$. Write $Q=\exp(2\pi i\tau)$, let $\Delta=Q\prod_{b\ge1}(1-Q^b)^{24}$, and let $E_4=1+240\sum_{b\ge1}\sigma_3(b)Q^b$ where $\sigma_3$ sums cubes of divisors. A basis of the cusp space is
\[
             U=\Delta E_4^3-696\Delta^2,\qquad V=\Delta^2 .
\]
Indeed its elements start with $Q+O(Q^3)$ and $Q^2+O(Q^3)$, and the dimension is two by the level-one dimension formula. From the first two coefficients after applying $T_2$ we get
\[
       T_2 U=20468736 V,\qquad T_2 V=U+1080V .
\]
Thus the normalized eigenforms are $U+x_\pm V$ with
$x_\pm=540\pm12\sqrt{144169}$. The eigenspaces are one-dimensional and preserved by all Hecke operators. The coefficients of $V$ at $5$ and $7$ are $-15040$ and $-985824$. Choose $N$ a sufficiently high power of $2$ and take these two primes. The new product is
\[
      J_5J_7=\frac{(x_+-x_-)^2\cdot15040\cdot985824}{35}
                     =35178194703089664 .
\]
Thus a rational integral class detects the first derivative at $23$, even though each auxiliary factor before dilation was zero.

\section{Periods and the primitive value}\label{period}

\subsection{The twist correspondence}

For a primitive Dirichlet character $\nu$ of conductor $c$ denote by $A_\nu$ the Artin line with geometric Frobenius $\nu(p)$ at $p\nmid c$. Over a coefficient field containing the character values it is the summand of $H^0(\Spec\Q(\zeta_c))$ with Betti vector $u\mapsto\nu(u)$ on the embeddings $\zeta_c\mapsto\zeta_c^u$. Write $v_\nu$ for the primitive twist of a normalized newform $v$. We give details of the following familiar comparison since the direction of the character affects the period.

\begin{lemma}\label{twist}
On realizations there is an isomorphism
\[
                        M(v_\nu)\simeq M(v)\otimes A_\nu
\]
induced, in both directions, by algebraic correspondences with coefficients in the field generated by those of $v$ and the values of $\nu$.
\end{lemma}

\begin{proof}
At primes away from the levels, the coefficients of the primitive twist are $\nu(p)a_p(v)$ by newform theory \cite{AL}. In particular its Hecke field lies in the indicated field by strong multiplicity one, applied also to conjugates. At every prime not dividing $c$ the local twist is unramified as a character, so the same coefficient relation holds at all indices prime to $c$, including those divisible by primes of the original level.

Use a common sufficiently high full level on the source. Pull back from the $v_\nu$ factor by the translations in \eqref{isog} with $d=1$, conductor $c$ and weights $\nu(a)$. Use closures of the graphs in smooth projective models. On holomorphic forms the result, after dividing by the rational differential multiplier, is
\[
                \nu(u)\Ga(\nu)\,\omega_{v^{[c]}}.
\]
In fact the translation sum at index $m$ is $\nu(u)\ol\nu(m)\Ga(\nu)$. On $\ol{\omega_{v_\nu^*}}$ the exponent changes sign, giving $\nu(u)\nu(-1)\Ga(\nu)\,\ol{\omega_{(v^*)^{[c]}}}$. Since pullback on a resolution followed by trace gives holomorphic or antiholomorphic forms on the smooth target, the calculation on the dense open determines these top-degree forms on the compactification.

For precision about the common target of these two lines, first realize the depleted form on a curve with just the marked point $1/R_0$ at sufficiently high level $R_0\ge5$. The degeneracy polynomial defining depletion induces a correspondence from $M(v)$ there. On the conjugate Hodge type the same coefficients apply to the conjugate differentials, giving $\ol{\omega_{(v^*)^{[c]}}}$. Pull back the product with $\Spec\Q(\zeta_c)$ by the map retaining that point and the order-$c$ Weil pairing of the full marking. This map is dominant on each target component and generically finite. Pullback of the $A_\nu$ line thus supplies exactly the factor $\nu(u)$, independently of the retained point. All maps on the elliptic powers are taken with the corresponding coordinates. This proves equality of the two images after complexification at every coefficient embedding.

Here both embeddings of realizations have algebraic left inverses. For the finite-level pullback use trace divided by degree on the displayed subspaces. More generally pair each embedding with the corresponding embedding for the conjugate coefficients and take its transpose, projecting back to the original summand. The composite is nonsingular by positivity of the Petersson pairing. Indeed the cup pairing on these top and conjugate-top types is the Petersson pairing up to nonzero factors, and the depleted first coefficient is one. The inverse of this endomorphism on the summand is a polynomial in it over the coefficient field by Cayley--Hamilton. The projections exist modulo homological equivalence by the modular motive construction \cite{SM,BC}. Choosing cycle representatives gives the asserted correspondences. The same argument applies if the intermediate marked-point space is realized as invariants at full level.
\end{proof}

\subsection{Determinant comparison}

Write $\delta(V)$ for the determinant of the comparison from Betti to de Rham realization, modulo $E^\times$. One has
\[
 \delta(\Q(1))=2\pi i,\qquad \delta(A_\nu)\sim_E\Ga(\ol\nu)^{-1}
\]
over the corresponding coefficient field. Indeed the de Rham vector $\sum_{a\bmod c}\ol\nu(a)\zeta_c^a$ has values $\nu(u)\Ga(\ol\nu)$ on the embeddings. By Lemma~\ref{twist} for $\ol\psi$ and by duality,
\[
 M(f)\otimes A_{\ol\psi}\simeq M(f^*)\simeq M(f)^\vee(-K).
\]
Taking determinants gives $\delta(M(f))^2\sim_E(2\pi i)^{-2K}\Ga(\psi)^2$. Similarly for $g$. Since $\Ga(\psi)\Ga(\varphi)/\Ga(\chi)\in E^\times$ by the same Galois action as in \eqref{invert}, we obtain
\begin{equation}\label{det}
         \delta(\cM(n))\sim_E
           (2\pi i)^{4n-2w}\Ga(\ol\chi)^{-2}.
\end{equation}
Here we used $\Ga(\chi)\Ga(\ol\chi)=\chi(-1)m_\chi$. This argument requires no assertion about a choice of square root of a period.

By \cite[Lemmas 2.1--2.2 and §7]{BC}, a generator of $\cB_{w,n}$ pairs with $\Omega$ to an $E^\times$-multiple of $(2\pi i)^h$. The determinant exact sequence gives
\[
             \cB_{w,n}=(2\pi i)^{-2}\delta(\cM(n))\,\cD_{w,n}
\]
as lines \cite[proof of Corollary 10.2]{BC}. Since $2n-w=h+2$, it follows that
\begin{equation}\label{target}
       \langle\cD_{w,n},\Omega\rangle
                   =E\,(2\pi i)^{-h-2}\Ga(\ol\chi)^2 .
\end{equation}
The two-dimensional plus part and the one-dimensional filtration used here have the same dimensions also when $h=0$.

\subsection{Proof of Theorem~\ref{main}}

In the nonpolar cases $n-w/2=1+h/2$. For $h>0$ the primitive value at $n$ is nonzero by absolute convergence. For $h=0$ use nonvanishing on the line one in unitary normalization \cite[Theorem 5.2]{Sha}. The only possible pole there is the contragredient pair \cite{Jac}. Moreover
\begin{equation}\label{complete}
             L^{(N)}(f\otimes g,n)\sim_E L(f\otimes g,n).
\end{equation}
Indeed the inverse local polynomials are over $E$ compatibly with conjugation \cite[§5]{BC}. In motivic normalization their reciprocal roots have absolute value at most $p^{w/2}$. Indeed the two local parameters in unitary normalization are tempered, and the Frobenius eigenvalues on inertia invariants in the kernel of monodromy of their tensor product have absolute values at most one. Here one can use local-global compatibility and purity for modular forms \cite{Car,Sai} or the local description in \cite{Jac} with the Ramanujan bound. Thus each omitted polynomial at $p^{-n}$ is nonzero.

From \eqref{before}, \eqref{unfoldresult} and \eqref{complete},
\begin{align*}
 \langle r_{\cD}(\Xi),\Omega\rangle
 &\sim_E i^w\pi^{j-n}
      \frac{\Ga(\ol\psi)\ol{\Ga(\varphi)}}{\Ga(\chi)}
                         L(f\otimes g,n)\\
 &\sim_E (2\pi i)^{-h-2}\Ga(\ol\chi)^2 L(f\otimes g,n).
\end{align*}
In the last step $\ol{\Ga(\varphi)}=\varphi(-1)\Ga(\ol\varphi)$,
$\Ga(\ol\psi)\Ga(\ol\varphi)\sim_E\Ga(\ol\chi)$, $j-n=-h-2$ and $w\equiv h\pmod 2$. Comparison with \eqref{target} proves the first line assertion. The second follows by compatibility with the functional equation, as in the proof of \cite[Corollary 10.2]{BC}. That determinant argument uses the primitive functional equation and the epsilon factor of the determinant, independently of the local hypothesis in their construction. More explicitly, the two archimedean factors are $\Gamma_{\C}(s)$ and $\Gamma_{\C}(s-K)$ up to constant normalization. At $j+1$ precisely the second has a simple pole. The determinant comparison in that proof gives
\[
 L'(f^*\otimes g^*,j+1)\sim_E
      (2\pi i)^2\delta(\cM(n))^{-1} L(f\otimes g,n).
\]
This also explains why calculating on the right avoids every possible zero of a correction factor on the left.

We make two descents. First write $\Xi=\sum_i \xi_i\otimes b_i$ with $\xi_i$ rational integral classes and $b_i\in E$. Good Hecke eigenvalues of $f^*$ and $g^*$, taken outside the level, generate $E$ over $\Q$. Indeed embeddings agreeing on them agree on the conjugate newforms by strong multiplicity one and hence on their coefficient field. The field is stable under conjugation, also seen from the relations at good primes and the Hecke recurrences. On $\Omega$ the classical good Hecke operators on the two factors act by precisely these eigenvalues. For their algebraic correspondences use the usual cyclic isogeny sums on the marked-point spaces and lift to full level by normalized trace and pullback. For primes not congruent to one use the usual diamond term, transporting the marked point. The two factors may now be acted on independently on the full product over $\Q$. Choose rational polynomials in these operators giving $b_i$ on $\Omega$ and apply their transposes to $\xi_i$. Their sum is rational and has the required pairing. Scholl's functoriality \cite[Theorem 1.1.6]{S} preserves integrality for all these correspondences.

Second, the maps forgetting level from $M$ to $m$ have graph closures whose pullbacks on the test forms are the same analytic differentials. Apply their transposes in the direction of trace to the product. The pairing is preserved up to a nonzero rational normalization of the copies at level $m$, and integrality is preserved again. This proves \eqref{line} for every indicated $m$.

\subsection{The pole}

If $g=f^*$ and $j=k=\ell$, we have $w=2K$ and $n=K+1$. Use the diagonal of $X_k(m)$, a cycle of codimension $K=n-1$ in the product. Its extended regulator pairs with $\Omega$ to
\[
 (2\pi i)^{-K}\int_{X_k(m)(\C)}
                 \omega_{f^*}\wedge\ol{\omega_{f^*}}
                   \sim_{\Q} \pi^K\lVert f^*\rVert_{\rm Pet}^2 ,
\]
at each embedding with the same rational multiplier. We use the Petersson norm at any one common level, without division by volume. The power follows by the $k$ fibre integrals and the base differential as in \eqref{powers}.

For comparison, unfold the ordinary lattice sum with $m\mid c$, $(d,m)=1$ and exponent $|c\tau+d|^{-2-2s}y^{1+s}$ against $y^{K+1}|f^*|^2$. The residue of the lattice kernel at zero is $\pi m^{-1}\prod_{p\mid m}(1-p^{-1})$. Indeed Poisson summation gives residue $\pi$ for the unrestricted lattice of covolume $y$ after including $y^{1+s}$. Each allowed coset modulo $m\Z^2$ contributes $1/m^2$ of it. The unfolded side is $C(K+1+s)$ times the Rankin series with the Dirichlet factor, as in \cite[Theorem 5.3]{BC}. The finite corrections at $K+1$ are nonzero algebraic factors over $E$ by the local bounds and the geometric series at bad primes. Thus
\[
       \Res_{s=K+1}L(f\otimes f^*,s)
             \sim_E \pi^{K+2}\lVert f^*\rVert_{\rm Pet}^2 .
\]
The norm of $f$ equals that of $f^*$ by reflection. Since $\chi=1$, \eqref{target} gives exactly the diagonal pairing. The simple pole on the right cancels the simple archimedean pole on the left, giving the finite nonzero value at $K$ by the same determinant comparison. This finishes the proof of Theorem~\ref{main}.\hfill$\square$

\section{Simultaneous regulators over abelian extensions}\label{abel}

Let $H/\Q$ be a finite abelian extension with group $G$, and put $Z_{m,H}=Z_m\times_{\Q}\Spec H$, viewed as a $\Q$-scheme. Index the Artin summands by characters $\nu$ with the geometric Frobenius convention of Lemma~\ref{twist}. Use a common coefficient field $E'$ containing $E$ and their values. Write $p_\nu$ for the projection onto $\cM\otimes A_\nu$ over $E'$ and $\cD_\nu$ for its de Rham determinant line in degree $w+1$ and twist $n$. Each projected Deligne group has rank one over $E'\coeff\R$. Write $L^*$ for the first nonzero Laurent coefficient.

\begin{theorem}\label{abelian}
There is a single rational integral class on $Z_{m,H}$, with a rational cycle summand of codimension $n-1$ allowed if $h=0$, whose extended regulator $v$ satisfies simultaneously for all $\nu$
\[
            E'\,p_\nu v=
              L^*(\cM\otimes A_\nu,n)\,\cD_\nu .
\]
One can take the cycle summand supported on the polar characters in the projection, and the motivic summand supported on the others. The polar characters are precisely those with $h=0$ and $g_\nu=f^*$.
\end{theorem}

\begin{proof}
By Kronecker--Weber, the Artin line in $H^0(\Spec H)$ is identified with the one used in Lemma~\ref{twist} by passing to a common cyclotomic field and using pullback and normalized trace. Apply Theorem~\ref{main} to $f,g_\nu$ at a common multiple of their levels. Use the isomorphism of Lemma~\ref{twist}, and change the levels of the original factors by the correspondences used in the proof of Theorem~\ref{main}. These are isomorphisms on the indicated realizations over $E'$, so they transport the determinant lines and the primitive $L$-functions, including the bad factors. Take cycle representatives of the homological projections as needed. Their action after the regulator is the prescribed action on realizations. The source class remains integral under these correspondences with coefficients, and cycle terms remain cycles.

Here is the rational descent for the simultaneous assertion. For each orbit under $\Gal(E'/E)$, where we take $E'=E(\nu:\nu\in\widehat G)$, choose one character. The construction for it is defined over $E(\nu)$, by the description of the correspondences and the character projector. Include the character projector on the output. Sum the coefficient conjugates over the orbit. These classes have coefficients in $E$ and give the required lines at every character, since the original equalities hold at all coefficient embeddings. The argument applies separately to the two summands, using zero at the complementary orbits. Remove the remaining $E$ coefficients by the Hecke polynomials in the proof of Theorem~\ref{main}, acting on the original two factors only. They act by the same scalars at every character. This proves the simultaneous assertion.
\end{proof}

\begin{corollary}\label{curves}
Let $E_1,E_2/\Q$ be elliptic curves not isogenous over $H$. On $(E_1\times E_2)_H$ there is a rational class in $H^3_{\intm}(-,\Q(2))$ whose $G$-translates have linearly independent real regulators on the $H^1\otimes H^1$ summand. In particular they span its $[H:\Q]$-dimensional real Deligne group.
\end{corollary}

\begin{proof}
Use modularity \cite{BCDT} and the modular parametrizations to project the two weight-two realizations onto those of the curves. A polar character would give a twist isomorphism on their rational Tate modules after extension of scalars, trivialized over $H$. Since invariants of the Hom space commute with coefficient extension, this would give a nonzero homomorphism over $H$ by Faltings' theorem \cite{Fal}. Hence there are no cycle summands. Each complex character component of the regulator is nonzero by Theorem~\ref{abelian}. On complexifying, the orbit matrix is the character table times an invertible diagonal matrix in character coordinates. It has rank $|G|$, as required.
\end{proof}

For example a quadratic extension gives two independent regulators, detected by the sum and the difference of a class and its conjugate. The difference is computed on the rational ground field using the quadratic twist of the second form. The integral extension of the graph was needed before passing to this decomposition.

\section{Second cohomology of modular abelian varieties}\label{abelianvar}

We now descend to rational determinants for varieties over number fields. Let $H/\Q$ be finite abelian, of degree $d$, and let $r_1(H)$ be its number of real embeddings. Write $A_v/\Q$ for the modular abelian variety attached to a weight-two newform $v$. We allow products up to $H$-isogeny of abelian varieties of either of the following types.
\begin{enumerate}
\item base changes of entire $A_v$, allowing complex multiplication,
\item $H$-simple factors of $(A_v)_H$ for $v$ without complex multiplication.
\end{enumerate}
In particular the second case includes, after taking products, all abelian varieties over number fields whose $H^1$ $L$-function is a product of $L$-functions of weight-two newforms without complex multiplication. The field is automatically abelian in that assertion by the theorem of Guitart and Quer as given in \cite[Theorem 20]{Bru}. Brunault's theorem in \cite{Bru} concerns $H^1$. We consider $H^2$ and tensor products of two first cohomologies.

For a realization $V$ over $H$ we take the underlying realization over $\Q$ by summing over the embeddings of $H$, or equivalently by induction. In particular the finite $L$-function is the one over $H$. Denote by $D(V)$ the degree-three Deligne group at twist two of this underlying realization, and by $\cD(V)$ its rational de Rham determinant line. By the \emph{integral existence assertion at two} we mean that some rational subspace $W$ of the image of the extended regulator, using Scholl-integral motivic classes and rational divisor classes, satisfies
\begin{equation}\label{full}
          W\coeff\R\xrightarrow{\ \sim\ }D(V),\qquad
          \det_{\Q} W=L^*(V,2)\cD(V).
\end{equation}
The first arrow is induced by inclusion. We always project to the indicated realization. Thus the determinant condition is imposed over $\Q$, before passing to real spans.

\begin{theorem}\label{abvar}
Let $A,B$ be as above, of dimensions $a,b$. Then \eqref{full} holds for both
\[
              H^1(A)\otimes H^1(B)\qquad\text{and}\qquad H^2(A).
\]
For the tensor product one obtains $dab-\operatorname{rank}\Hom_H(A,B)$ independent real regulators of integral motivic classes, completed by $\operatorname{rank}\Hom_H(A,B)$ divisors. For $H^2(A)$ the corresponding total dimension is
\[
                   \frac{d a^2+r_1(H)a}{2},
\]
of which $\operatorname{rank}\operatorname{NS}(A/H)$ dimensions are supplied by divisors over $H$.
\end{theorem}

Here $\operatorname{NS}(A/H)$ is the group of divisor classes over $H$ modulo algebraic equivalence, up to torsion. We will also use the tensor assertion for the Jacobians of curves. We prove the determinant descent explicitly, since a real spanning assertion alone would lose the rational factor in \eqref{full}.

\subsection{Artin lines of weight two}\label{art}

For $A_\alpha(-1)$, with $\alpha$ a primitive Dirichlet character, the calculation is that for $A_\alpha$ at one. Use coefficients containing the character values. Let $b_\alpha$ be the Betti vector $u\mapsto\alpha(u)$ of §\ref{period}. The de Rham basis is $\Ga(\ol\alpha)b_\alpha$. If $\alpha$ is even the Deligne group is a line, with that de Rham structure. For nontrivial even $\alpha$ of conductor $c$, the logarithmic regulator of
\[
            \sum_{x\bmod c}^{\times}\ol\alpha(x)\,[1-\zeta_c^x]
\]
is $-\Ga(\ol\alpha)L(\alpha,1)b_\alpha$, by expanding $\log|1-z|$ radially and summing the character. Integrality follows since the sum of the coefficients is zero and the ratios $(1-\zeta_c^x)/(1-\zeta_c)$ are units for $x$ prime to $c$. For $\alpha=1$ use the cycle $1$ and the residue of $\zeta(s)$.

For odd $\alpha$ the Deligne group is zero. Its determinant line in degree zero has de Rham generator $\Ga(\ol\alpha)/(2\pi i)$ by the comparison of the plus Betti basis at twist one with the de Rham basis. Multiplication by $L(\alpha,1)$ leaves the standard determinant line of the zero space. Indeed the Fourier series of the periodic sawtooth function gives
\[
       \Ga(\ol\alpha)L(\alpha,1)
        =-\pi i\sum_{x=1}^{c-1}\ol\alpha(x)(x/c-1/2).
\]
Both calculations are the elementary Dirichlet formulas \cite{Was}. The statements hold simultaneously for all embeddings, including when the determinant of a zero space occurs.

The determinant of $M(v)$ for weight two is $A_{\varepsilon_v}(-1)$, where $\varepsilon_v$ is the nebentype. This identification is induced by correspondences. Indeed Lemma~\ref{twist} and the cup pairing give a perfect pairing into this Artin twist. On the two-dimensional Galois representation the determinant has that character by the Hecke polynomial. Absolute irreducibility makes the pairing into it unique up to scale, hence alternating. Projecting to the exterior square and using the dual correspondence gives the isomorphism. The Artin calculation therefore applies to this determinant and to all its character twists.

\subsection{Splitting the first cohomology}

Choose a finite Galois coefficient field $J/\Q$ sufficiently large for all splittings and characters below. There is a decomposition
\begin{equation}\label{split}
 H^1(A)_J=\bigoplus_{i=1}^{a} U_i,\qquad
                U_i\simeq M(v_i)|_H ,
\end{equation}
where $v_i$ are weight-two newforms with a chosen coefficient embedding, and the individual summands on the left are permuted by coefficient Galois. We explain both assertions.

For an entire modular variety use the idempotents of the Hecke field and the modular realization of its $H^1$. For an $H$-simple factor $B_0$ of $(A_v)_H$ with $v$ non-CM, write $(A_v)_H\sim B_0^b$,
$D_0=\operatorname{End}_H^0(B_0)$ and $k_0$ for its centre. Put $t^2=[D_0:k_0]$. By \cite[Theorem 17]{Bru}, the Hecke field $K_v$ is maximal commutative in $M_b(D_0)$, contains $k_0$, and $[K_v:k_0]=bt$. Hence $\dim B_0=t[k_0:\Q]$. Choose a maximal subfield of $D_0$ over $k_0$. Its primitive idempotents after extension to $J$ cut $H^1(B_0)$ into summands of dimension two, permuted by coefficient Galois. In each matrix block of $M_b(D_0)\otimes J$ they are equivalent to the primitive idempotents of $K_v\otimes J$. Matrix units realizing these equivalences give the isomorphisms in \eqref{split}. Take a fixed isogeny for a product decomposition. This proves the assertions without a rational splitting of a division algebra over its centre.

We record the effect on changing the identifications on the right of \eqref{split}. For a non-CM factor, the correspondence space on $H^1$ between isomorphic restricted rank-two pieces is one-dimensional over $J$, by the same matrix blocks or \cite[Lemma 18]{Bru} and Faltings' theorem. We use here the space of homomorphisms of abelian varieties up to isogeny, with the indicated idempotents and coefficients. Since both ambient modular varieties are defined over $\Q$, $G$ acts on this space by a character. It follows that under induction to $\Q$ the isomorphism takes a given character summand to a single character summand. Explicitly, its conjugates on the copies indexed by $u\in G$ differ from the original map by a character in $u$. Multiplication by that character permutes the character vectors. The same applies to a tensor of two such maps or an exterior square. For entire modular factors, including CM ones, the identifications are chosen directly from the decomposition over $\Q$, so coefficient conjugation there already carries each identified copy to the conjugate copy.

\subsection{Proof of Theorem~\ref{abvar}}

Use \eqref{split} for both varieties. For the tensor product we obtain all pairs of indices. For $H^2(A)$ use
\[
 H^2(A)_J=\bigwedge\nolimits^2 H^1(A)_J
       =\bigoplus_{i<j} U_i\otimes U_j
                   \ \oplus\ \bigoplus_i\det U_i .
\]
These identifications on realizations are induced by algebraic correspondences in both directions. For example cup product uses the diagonal and the inclusion into $H^1\otimes H^1$ is the $(1,1)$ part of pullback by addition, divided by two for the inverse on alternating tensors. The Künneth projectors are polynomials in multiplication by an integer greater than one.

After induction, each tensor term is a sum over $\nu\in\widehat G$ of $M(v_i)\otimes M(v'_j)\otimes A_\nu$. Each determinant term gives the lines $A_{\varepsilon_{v_i}\nu}(-1)$. These are the usual induction identities for restrictions from $\Q$, realized here by the isomorphism of the underlying varieties with their products with $\Spec H$ when the varieties descend to $\Q$. Use Theorem~\ref{abelian} and §\ref{art} on these terms. To transport classes to $H^1(A_v)$ use the Abel map and a quotient of the Jacobian, with inverses on the summands obtained by polarizations. One may use a rational divisor of degree one with rational coefficients to define the curve projectors. All the integral classes remain integral under the resulting correspondences.

In detail, form in $D(V)\coeff J$ the direct sum of the lines
\[
                        L^*(P,2)\,\cD(P)
\]
for the summands $P$ with one-dimensional Deligne group. Insert the zero space for the groups of dimension zero. In the determinant the latter terms contribute the trivial rational structure by §\ref{art}. The direct sum is contained in the extended rational regulator image tensored with $J$. It is stable under $\Gal(J/\Q)$ acting on the coefficient factor. Indeed the idempotents in \eqref{split} are permuted. By the character observation above, even after changing the identifications with restricted newforms, each induced summand is carried to a single isomorphic summand with conjugated coefficients. An interchange of two indices in the exterior square merely uses the signed interchange map. Such isomorphisms transport the entire primitive $L$-tuple and its determinant structure, hence the specified line. For example, if in component $u$ the two identifying maps have factors $\lambda(u)$ and $\mu(u)$, their tensor changes a character vector by multiplication by $\lambda\mu$ in the component coordinates. This is a permutation of the full set of characters. Thus the polar and nonpolar parts are separately stable.

Taking invariants yields a rational subspace in the original image by averaging the coefficient conjugates of preimages. Determinants and leading terms multiply on direct sums. Thus \eqref{full} holds after coefficient extension. It descends to $\Q$ since a real ratio which in $\R\coeff J$ belongs to $1\otimes J^\times$ lies in $\Q^\times$.

For the tensor there are $dab$ rank-one Deligne groups. For the exterior square there are $d\binom a2$ from the distinct pairs and one for each even twist of each determinant. Since $\varepsilon_{v_i}$ is even, the latter number is $a(d+r_1(H))/2$. Finally each polar tensor contributes exactly one Tate class by irreducibility and duality, and the polar Artin terms are exactly the trivial characters. All other terms have no such invariant. Faltings' isogeny theorem identifies the number of Tate classes for the tensor with $\operatorname{rank}\Hom_H(A,B)$, using a polarization. For the exterior square it identifies them with the symmetric homomorphisms to the dual, hence with divisor classes up to isogeny. This proves the counts.\hfill$\square$

\section{Products of curves and Kummer varieties}\label{kum}

For a number field $T$ put $s(T)=r_1(T)+r_2(T)$, the number of archimedean places. The permutation realization below can have a nonabelian splitting field.

\begin{lemma}\label{artfield}
The assertion \eqref{full} holds for $H^0(\Spec T)(-1)$. Its extended regulator uses one cycle and $s(T)-1$ units.
\end{lemma}

\begin{proof}
After twisting this is the calculation for $\zeta_T$ at one. In the coordinates of the $s(T)$ places the de Rham determinant generator is, up to a nonzero rational factor,
\[
                     \sqrt{|\operatorname{disc} T|}/(2\pi)^{r_2(T)}.
\]
Indeed the embeddings of an integral basis have determinant a square root of the discriminant. In passing to the Deligne quotient one divides by the plus Betti basis at twist one, with a factor $2\pi i$ times the difference of the two embedding vectors in each complex pair. Taking averages as the other coordinates costs only powers of two. The analytic class number formula therefore gives $L^*\cD$ generated by the ordinary field regulator up to a nonzero rational scalar. The logarithms of fundamental units together with the constant vector of the cycle $1$ have precisely this determinant, by the product formula. The units lie in $\K_1(\OO_T)$.
\end{proof}

\begin{corollary}\label{surfaces}
Let $H$ and the abelian varieties be as in Theorem~\ref{abvar}.
\begin{enumerate}
\item The integral existence assertion at two holds for the entire second cohomology of the product of two smooth projective geometrically connected curves over $H$ if both Jacobians are as in that theorem. This includes $X_1(m)\times X_1(m')$ after base change to $H$.
\item Let $Y$ be any $2$-covering of $A$ with $a\ge2$. Let $X$ be the associated smooth Kummer variety, and write its fixed-point scheme before resolution as $\coprod_i\Spec T_i$. Then \eqref{full} holds for $H^2(X)$. The additional contributions to the extended regulator, beyond those of $H^2(A)$, are one divisor and $s(T_i)-1$ integral motivic classes per closed point $i$.
\end{enumerate}
\end{corollary}

\begin{proof}
For (i) the cross term is the tensor product in Theorem~\ref{abvar} by the Jacobian correspondence. The other two terms are two copies of $H^0(\Spec H)(-1)$ on the underlying $\Q$-scheme. Apply Lemma~\ref{artfield}. The modular curve assertion follows from the newform decomposition of the Jacobian.

For (ii) write $T$ for the fixed-point scheme, an $A[2]$-torsor. Following \cite[§2]{SZ}, blow up $Y$ along $T$ and take the quotient by the lifted involution. After choosing any geometric point of $T$ as origin the involution is negation. Averaging the graphs of these identifications with $A$ gives an algebraic correspondence over $H$ inducing the identification on cohomology, since translation acts trivially. Averaging the inverse graphs supplies the inverse there. The blowup formula adds $H^0(T)(-1)$ in degree two. The involution acts trivially on the original second cohomology and fixes the exceptional projective spaces pointwise. Pullback and half the trace for the quotient thus give on realizations
\[
                 H^2(X)\simeq H^2(A)\oplus H^0(T)(-1).
\]
All these maps and their inverses on the indicated pieces are given by algebraic correspondences. In particular the degree shifts on the exceptional pieces take units to degree-three classes of twist two and points to divisors. Applying Scholl's functoriality, Theorem~\ref{abvar} and Lemma~\ref{artfield} proves (ii). A rational point on $Y$ is unnecessary.
\end{proof}

\subsection{Four unit classes and one Rankin class on a Kummer K3 surface}

Take $A=E_1\times E_2$ over $\Q$, where
\[
            E_1:\ y^2=x^3-x,\qquad E_2:\ y^2=x^3+x^2-x .
\]
They have good reduction at $3$ and respectively four and six points over $\F_3$, so they are not isogenous over $\Q$. Take the trivial covering. All four points of $E_1[2]$ are rational. The second curve has two rational $2$-torsion points including the origin, and one conjugate pair with $x=(-1\pm\sqrt5)/2$. Therefore
\[
                  T=8\Spec\Q\ \amalg\ 4\Spec\Q(\sqrt5),
\]
where the coefficients denote disjoint copies. The exceptional summand contributes twelve divisors and four independent classes, each obtained from $(1+\sqrt5)/2$ on one of the quadratic components. The abelian part contributes two divisors and one integral regulator from the pair of newforms. In total the extended regulator has a rational subspace with fourteen divisor classes and five motivic classes, giving the required determinant in dimension nineteen.

\section*{Acknowledgment}

I proposed studying the arithmetic tensor curve papers with a view to using their constructions and intermediate lemmas on problems beyond the questions treated there. In this case the calculation for two elliptic curves in \cite[§5]{ATC} suggested looking for a way to retain a nonzero trace difference after imposing integral conditions in higher weight.

Astra, an AI assistant from OpenAI, selected the Rankin--Selberg problem, developed the arithmetic extension and the two-prime construction, checked the calculations and wrote this paper. The accompanying program checks finite instances of the identities used in the proof.

\end{document}